\documentclass{article}
\usepackage{amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Expansions and end extensions of uncountable models of B Sigma n}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\rcas}{\mathrm{RCA}_0^*}
\newcommand{\wkls}{\mathrm{WKL}_0^*}
\newcommand{\I}{\mathrm{I}}
\newcommand{\B}{\mathrm{B}}
\renewcommand{\exp}{\mathrm{exp}}
\newcommand{\Ack}[1]{\mathrm{Ack}(#1)}
\newcommand{\cod}{\mathrm{Cod}}

\title{Expansions and end extensions of\\
uncountable models of $\B\Sigma_n$}
\author{Mengzhou Sun\footnote{University of Warsaw, Institute of Mathematics. email: \texttt{m.sun3@uw.edu.pl}}}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We construct a model $M$ of $\B\Sigma_1+\exp$ with a $\Delta_1$-definable
infinite binary tree which has no path in $\mathcal P(M)$.
Consequently, $M$ does not expand to a model of $\wkls$ and has no
proper end extension satisfying $\I\Delta_0$. For each $n\geq 2$ we
construct a model of $\B\Sigma_n$ with no proper $\Sigma_n$-elementary
end extension.
\end{abstract}

\section{Introduction}

Simpson and Smith \cite[Theorem~4.6]{SS} proved that every countable
model $(M,\mathcal X)$ of $\rcas$ extends to a model $(M,\mathcal Y)$
of $\wkls$.
In 1989 Wilkie and Paris \cite{WP} proved that every countable model of
$\B\Sigma_1+\exp$ has a proper end extension satisfying $\I\Delta_0$.
Adamowicz \cite{Adamowicz} extended this to models of countable cofinality.
Enayat and Wong \cite[Corollary~4.2]{EW} showed that a model of
$\B\Sigma_1+\exp$ has such an end extension if and only if it expands
to a model of $\wkls$.

How far do these results extend to uncountable models?
Enayat and Wong \cite[Question~6.3]{EW} asked whether countable
$\Delta^0_1$-generation suffices in the Simpson--Smith theorem.
Dimitracopoulos and Paschalis \cite[Problem~4]{DP} asked whether the
Wilkie--Paris theorem holds for models of arbitrary cardinality.
Fiori-Carones et al.\ \cite[Question~3.11]{FKWY} asked whether every
infinite binary tree in a model $(M,\mathcal X)$ of $\rcas$ has a path
in $\mathcal P(M)$. We answer all three negatively.

For $n\geq 2$, Paris and Kirby \cite[Theorem~B]{PK} proved that every
countable model of $\B\Sigma_n$ has a proper $\Sigma_n$-elementary end
extension. Clote \cite[Question~2, p.~39]{Clote1985} asked in 1985
whether the countability assumption could be dropped. In 1987 he
claimed an affirmative answer \cite[Theorem~5]{Clote}, but retracted
the claim in 1998 and stated the corresponding result for models of
$\I\Sigma_n$ \cite[p.~302]{Addendum}.
The question was subsequently raised by Dimitracopoulos
\cite[Problem~4]{D} and Dimitracopoulos and Paschalis
\cite[Problem~2]{DP}. We answer it negatively for every $n\geq 2$.

Throughout, \emph{definable} means definable with parameters.
Over $\I\Delta_0$, $\I\Sigma_n$
and $\B\Sigma_n$ denote $\Sigma_n$-induction and $\Sigma_n$-collection,
respectively. The axiom $\exp$ asserts the totality of exponentiation.
The theory $\rcas$ is obtained from $\mathrm{RCA}_0$ by replacing
$\I\Sigma^0_1$ with $\I\Delta^0_0+\exp$ and retaining
$\Delta^0_1$-comprehension. Adding weak K\"onig's lemma gives $\wkls$.

For $M\models\I\Delta_0$ and $c\in M$, let $\Ack{c}$ be the set of
all $x\in M$ such that the $x$-th binary digit of $c$ is $1$. We call
such sets \emph{$M$-finite}. If $L\models\I\Delta_0$ is an end extension
of $M$, we put $\cod(L/M)=\{\Ack{c}\cap M:c\in L\}$.

A \emph{binary tree} in $M$ is a set $T$ of $M$-finite binary strings
closed under initial segments. It is \emph{infinite} if it has a node
of every length in $M$. An \emph{infinite path} (or simply a \emph{path})
through $T$ is a set $P\subseteq M$ whose characteristic function $\chi_P$
satisfies $\chi_P\!\upharpoonright a\in T$ for every $a\in M$.
In a model $(M,\mathcal X)$, we do not require $P\in\mathcal X$ in general.

\section{Paths through infinite binary trees}

\begin{theorem}\label{thm:first}
There is an uncountable model $M\models\B\Sigma_1+\exp+\neg\I\Sigma_1$
with a $\Delta_1$-definable infinite binary tree having no path in
$\mathcal P(M)$.
\end{theorem}

Our proof combines a result from reverse mathematics with a theorem that arose in the study of models of set theory.
Fiori-Carones et al.\ used their
isomorphism theorem to show that if $\I\Sigma_1(A)$ fails, some
$\Delta_1(A)$-definable infinite binary tree has no path definable in
$(M,A)$.
Shelah proved that every countable structure in a countable language
has an elementary extension in which every definable ranked tree has
only definable branches. Applying this to the full binary tree, ranked
by length, gives a rather classless model (Definition~\ref{def:class}).

\begin{theorem}[Fiori-Carones et al.\ {\cite[Theorem~3.9]{FKWY}}]
\label{thm:tree}
Let $(M,\mathcal X)\models\rcas$ and let $A\in\mathcal X$ be such that
$(M,A)\models\neg\I\Sigma_1(A)$. There is a $\Delta_1(A)$-definable
infinite binary tree $T$ such that no infinite path $P\subseteq M$
through $T$ is arithmetically definable in $(M,A)$.
\end{theorem}

\begin{definition}\label{def:class}
A model $M\models\I\Delta_0+\exp$ is \emph{rather classless} if a set
$P\subseteq M$ is definable in $M$ whenever $P\cap[0,a)$ is $M$-finite
for every $a\in M$.
\end{definition}


\begin{theorem}[Shelah {\cite[Theorem~12]{Shelah}}, see also Enayat
{\cite[Theorem~5.9(b)]{Enayat}}]\label{thm:shelah}
Every countable model of $\I\Delta_0+\exp$ has an uncountable rather
classless elementary extension.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:first}]
By Theorem~\ref{thm:shelah}, take an uncountable rather classless
elementary extension $M$ of a countable model of
$\B\Sigma_1+\exp+\neg\I\Sigma_1$.
Let $\mathcal X$ be the family of $\Delta_1$-definable subsets of $M$.
Then $(M,\mathcal X)$ is a model of $\rcas$.

Apply Theorem~\ref{thm:tree} to $(M,\mathcal X)$ with $A=\varnothing$.
If $P\subseteq M$ were a path through the resulting tree, then for each
$a\in M$ the node of length $a$ on this path would code $P\cap[0,a)$.
Hence $P$ would be definable in $M$, a contradiction.
\end{proof}

\begin{corollary}
The model $M$ of Theorem~\ref{thm:first} does not expand to a model
of $\wkls$ and has no proper end extension satisfying $\I\Delta_0$.
\end{corollary}

\section{Elementary end extensions}

\begin{theorem}
For every $n\geq 2$ there is an uncountable model
$M\models\B\Sigma_n+\neg\I\Sigma_n$ with no proper $\Sigma_n$-elementary
end extension. For $n=2$, $M$ has no proper $\Sigma_1$-elementary end
extension satisfying $\I\Delta_0$.
\end{theorem}

\begin{proof}
As before, choose an uncountable rather classless model
$M\models\B\Sigma_n+\neg\I\Sigma_n$.
Let $A=0^{(n-1)}$ be the $(n-1)$st jump of the empty set in $M$.
Then $A$ is $\Sigma_{n-1}$-definable. Since every $\Sigma_n$ formula
is equivalent in $M$ to a $\Sigma_1(A)$ formula,
$(M,A)\models\neg\I\Sigma_1(A)$.

Suppose $L\models\I\Sigma_{n-2}$ is a proper $\Sigma_{n-1}$-elementary
end extension of $M$.
Since $\I\Sigma_{n-2}$ is $\Pi_n$-axiomatizable
and holds in $M$, this covers both
cases of the theorem.
We claim that $A\in\cod(L/M)$.

Write $z\in A$ as $\exists u\,\theta(z,u)$ with $\theta\in\Pi_{n-2}$.
Fix $d\in L\setminus M$. Since $M\models\exp$, we have
$L\models\exists y<d\,(y=2^x)$ for every $x\in M$.
By $\Delta_0$-overspill there is $b\in L\setminus M$ such that
$2^b$ exists in $L$.
Put
\[
  C=\{z<b : L\models\exists u<b\,\theta(z,u)\}.
\]
Since $C$ is $\Pi_{n-2}$-definable in $L$ and $2^b$ exists,
$\I\Sigma_{n-2}$ gives a code for $C$. If $z\in A$, a witness $u\in M$
still satisfies $\theta(z,u)$ in $L$ by elementarity, and $u<b$.
Conversely, if $z\in C\cap M$, then $L\models\exists u\,\theta(z,u)$,
so $z\in A$ by $\Sigma_{n-1}$-elementarity. Thus $A=C\cap M$.

Now apply Theorem~\ref{thm:tree} to $(M,\cod(L/M))$ and $A$.
The resulting tree belongs to $\cod(L/M)$ and hence has a path as $(M,\cod(L/M))\models\wkls$.
As in the proof of Theorem~\ref{thm:first}, this path would be
definable in $M$, a contradiction.
\end{proof}

\section*{Acknowledgement}

The proofs of the main results were obtained by GPT-6.2 Astra.
The manuscript combines human-written and AI-generated text.
The author understands all the material presented here and takes
full responsibility for the paper.


\begin{thebibliography}{99}

\bibitem{Adamowicz}
Z.~Adamowicz,
\href{https://doi.org/10.4064/fm-136-3-133-145}{End-extending models of
$\I\Delta_0+\exp+\B\Sigma_1$},
\emph{Fund. Math.} \textbf{136} (1990), 133--145.

\bibitem{CLY}
C.~T.~Chong, W.~Li and Y.~Yang,
\href{https://doi.org/10.1017/bsl.2014.14}{Nonstandard models in
recursion theory and reverse mathematics},
\emph{Bull. Symbolic Logic} \textbf{20} (2014), 170--200.

\bibitem{Clote1985}
P.~Clote,
\href{https://doi.org/10.1007/BFb0075306}{Partition relations in arithmetic},
in \emph{Methods in Mathematical Logic},
Lecture Notes in Math. \textbf{1130} (1985), 32--68.

\bibitem{Clote}
P.~Clote,
\href{https://doi.org/10.4064/fm-127-2-163-170}{A note on the
MacDowell--Specker theorem},
\emph{Fund. Math.} \textbf{127} (1987), 163--170.

\bibitem{Addendum}
P.~Clote,
\href{https://doi.org/10.4064/fm-158-3-301-302}{Addendum to
``A note on the MacDowell--Specker theorem''},
\emph{Fund. Math.} \textbf{158} (1998), 301--302.

\bibitem{D}
C.~Dimitracopoulos,
\href{https://doi.org/10.1016/S0304-3975(00)00110-9}{On end extensions of
models of subsystems of Peano arithmetic},
\emph{Theoret. Comput. Sci.} \textbf{257} (2001), 79--84.

\bibitem{DP}
C.~Dimitracopoulos and V.~Paschalis,
\href{https://doi.org/10.1007/s00153-019-00708-4}{End extensions of models of fragments of PA},
\emph{Arch. Math. Logic} \textbf{59} (2020), 817--833.

\bibitem{Enayat}
A.~Enayat,
\href{https://doi.org/10.1017/jsl.2026.10199}{Models of set theory: extensions and dead-ends},
\emph{J. Symbolic Logic} (2026), published online.

\bibitem{EW}
A.~Enayat and T.~L.~Wong,
\href{https://doi.org/10.1016/j.apal.2016.12.003}{Unifying the model theory
of first-order and second-order arithmetic via $\wkls$},
\emph{Ann. Pure Appl. Logic} \textbf{168} (2017), 1247--1283.

\bibitem{FKWY}
M.~Fiori-Carones, L.~A.~Ko{\l}odziejczyk, T.~L.~Wong and K.~Yokoyama,
\href{https://doi.org/10.4171/JEMS/1522}{An isomorphism theorem for models
of weak K\"onig's lemma without primitive recursion},
\emph{J. Eur. Math. Soc.} \textbf{28} (2026), 3203--3233.

\bibitem{PK}
J.~B.~Paris and L.~A.~S.~Kirby,
\href{https://doi.org/10.1016/S0049-237X(08)72003-2}{$\Sigma_n$-collection
schemas in arithmetic}, in \emph{Logic Colloquium '77},
Stud. Logic Found. Math. \textbf{96} (1978), 199--209.

\bibitem{Shelah}
S.~Shelah,
\href{https://doi.org/10.1016/0003-4843(78)90009-8}{Models with second order
properties II. Trees with no undefined branches},
\emph{Ann. Math. Logic} \textbf{14} (1978), 73--87.

\bibitem{SS}
S.~G.~Simpson and R.~L.~Smith,
\href{https://doi.org/10.1016/0168-0072(86)90074-6}{Factorization of
polynomials and $\Sigma^0_1$ induction},
\emph{Ann. Pure Appl. Logic} \textbf{31} (1986), 289--306.

\bibitem{WP}
A.~Wilkie and J.~Paris,
\href{https://doi.org/10.1016/S0049-237X(08)70042-9}{On the existence of
end extensions of models of bounded induction}, in \emph{Logic,
Methodology and Philosophy of Science VIII},
Stud. Logic Found. Math. \textbf{126} (1989), 143--161.

\end{thebibliography}
\end{document}